\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,
  urlcolor=blue!40!black,pdftitle={An averaged Iwasawa approach to Mordell over Q},
  pdfsubject={Proof candidate for independent review}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\cG}{\mathcal G}
\newcommand{\cS}{\mathcal S}
\newcommand{\cE}{\mathcal E}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fs}{\mathfrak s}
\newcommand{\Ubar}{\overline U}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GSp}{GSp}
\DeclareMathOperator{\USp}{USp}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sha}{Sha}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arXiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}

\title{An averaged Iwasawa approach\\to Mordell over \texorpdfstring{$\Q$}{Q}\\[13pt]
  \large Proof candidate for independent review}
\author{}
\date{20 September 2026}

\begin{document}
\maketitle

\begin{abstract}
We develop a proposed direct argument for finiteness of rational points on a smooth
projective curve over $\Q$ of genus at least two. The framework is the unipotent Albanese
method of Kim. Its proposed additional ingredient is an aggregate bound for algebraic
multiplicities of a torsion Iwasawa module, summed over a rectangular window of symplectic
highest weights and scalar characters. Character concentration for the graded surface Lie
algebra then gives an averaged, rather than pointwise, bound for the global $H^2$
obstruction. The average suffices for a cumulative Selmer dimension inequality along a
subsequence of depths.

The construction uses the actual Galois image only as a closed subgroup of the full
symplectic similitude group. Transferring nonzero annihilators to the ambient Iwasawa
algebra removes any dependence on Tate-module semisimplicity or reductivity of actual
monodromy. Bogomolov's homothety theorem is retained. The argument uses neither
Parshin's construction nor the Faltings--Vojta auxiliary-section method.

\vspace{15pt}
\noindent\textbf{Status and scope.} This manuscript records a proof candidate and
supplies the calculations for mathematical review. It is not an announcement of an
established new proof, and makes no priority claim. The aggregate multiplicity argument
and its combination with the character estimates require independent verification. The
proposed conclusion is over $\Q$; the extension to arbitrary number fields is not
established here. The draft was prepared with AI assistance and has not undergone external
mathematical refereeing.
\end{abstract}

\clearpage
\tableofcontents
\clearpage

\section{The proposed conclusion and its dependencies}

Let $C/\Q$ be smooth, projective and geometrically connected, of genus $g\ge 2$, and let
$J$ be its Jacobian. If $C(\Q)$ is empty there is nothing to prove; otherwise choose a
rational base point. Fix a prime $p\ge 5$ of good reduction. Let $U$ be the geometric
pro-unipotent $\Q_p$-fundamental group of $C$, equipped with its Galois action, and write
\[
  V_n=\gr_n\Lie U,\qquad d_n=\dim V_n,\qquad W_n=V_n^*(1).
\]
The lower central quotient of depth $N$ is denoted by $U_N$. Fix one finite set $T$ of
places containing $p$, infinity and the bad primes; we may enlarge it by a fixed finite
set when making a fixed auxiliary field extension. Put
\[
  h_n=\dim H^2(G_{\Q,T},V_n),\qquad
  D_N=\sum_{n\le N}d_n,\qquad \lambda=g+\sqrt{g^2-1}.
\]
All cohomology is continuous. All implied constants may depend on the fixed curve, prime,
auxiliary fields, groups and modules, but not on $n$, $N$ or the highest-weight cutoffs.

\begin{proposition}[Conclusion sought by the candidate]\label{prop:conclusion}
Assuming the aggregate multiplicity estimate and the surface-Lie character estimates
proved provisionally below are valid in their stated categories, the argument gives
\begin{equation}\label{eq:main-average}
  \frac{1}{N}\sum_{N\le n<2N}\frac{h_n}{d_n}\longrightarrow 0.
\end{equation}
Consequently, for some finite depth $N$, it gives
\begin{equation}\label{eq:main-dimension}
  \dim H^1_f(G_{\Q,T},U_N)<\dim\bigl(U_N^{\mathrm{dR}}/F^0\bigr).
\end{equation}
Kim's dimension criterion then implies that the Chabauty--Kim set at that depth is finite,
and in particular that $C(\Q)$ is finite.
\end{proposition}

The intended advance is the proof of the estimates underlying this conditional deduction,
not the dimension criterion itself. Eventual finiteness of Chabauty--Kim sets should not be
confused with their eventual equality with $C(\Q)$; no equality assertion is made.

The arithmetic inputs are Bogomolov's scalar theorem~\cite{bogomolov}, the unramified
Iwasawa torsion theorem in Venjakob~\cite{venjakob}, global and local duality, and Kim's
unipotent Albanese theory~\cite{kim-albanese}. The analytic algebra input is the relation
between bounded measures and completed enveloping algebras~\cite{ardakov-wadsley}. The
full symplectic group provides representation-theoretic complete reducibility;
semisimplicity of the Galois action is never assumed.

Kim already proposed noncommutative Iwasawa theory as a route to these cohomological
bounds~\cite{kim-iwasawa}. Fu's multiplicity results for products of $\mathrm{SL}_2$~\cite{fu}
motivated an initial special-case calculation, but the rectangular aggregate estimate
below is not attributed to Fu. An earlier fixed-rank auxiliary-section construction in
this investigation was identified with the curve case of the established Faltings--Vojta
method~\cite{faltings}; it is not used here. Xie--Yang's new proof of
semisimplicity~\cite{xie-yang} motivated the investigation, but the ambient-group argument
removes it as an input.

\section{Aggregate algebraic multiplicities and ambient transfer}\label{sec:aggregate}

This section supplies the algebraic estimate proposed for the argument. Its proof is
recorded in detail for independent audit, particularly at the passage from an integral
image order to its reduction modulo $p$. The estimate concerns a family of
representations, rather than an individual highest weight. The use of completed
enveloping algebras is related to the methods of~\cite{ardakov-wadsley,fu}; the aggregate
estimate below is not being attributed to either reference.

\subsection{The ambient group and the assertion}\label{sec:ambient-group}

Fix an odd prime $p$, and set
\[
  S=\Sp_{2g,\Q_p},\qquad D=\dim S=g(2g+1).
\]
Use the standard split integral model of $S$, and put
\[
  \cS=\ker\bigl(\Sp_{2g}(\Z_p)\longrightarrow\Sp_{2g}(\F_p)\bigr),\qquad
  Z=1+p\Z_p,\qquad \cG=Z\times\cS.
\]
These are uniform pro-$p$ groups. The map $(u,s)\mapsto us$ identifies $\cG$ with a compact
open subgroup of $\GSp_{2g}(\Q_p)$. Its inverse on this subgroup uses the unique square
root near $1$ of the multiplier. Let $\chi$ denote the character of the first factor, and
write
\[
  \Lambda_0=\Z_p[[\cG]],\qquad \Lambda=\Lambda_0[1/p].
\]
The notation $\Lambda$ means the bounded rational Iwasawa algebra. In particular, its
elements have a common bound on the denominators of their ordered Iwasawa coefficients.

Choose the fundamental weights $\omega_1,\ldots,\omega_g$ of $S$. For a dominant weight
$\lambda=\sum_i a_i\omega_i$, with $a_i\ge 0$, set $\|\lambda\|=\sum_i a_i$. Let $E_\lambda$
be the absolutely irreducible algebraic $\Q_p$-representation of highest weight $\lambda$,
and put $e_\lambda=\dim E_\lambda$. The representations $E_\lambda\otimes\chi^j$ are
understood as representations of $S\times\mathbb G_m$, restricted to $\cG$. No parity
condition is imposed in this family. The representations which descend to the algebraic
group $\GSp_{2g}$ form a subfamily, which is sufficient for the application.

\begin{proposition}[Proposed aggregate multiplicity estimate]\label{prop:aggregate}
Let $M$ be a finitely generated torsion left $\Lambda$-module. There is a constant $C_M$
such that, for all integers $K,N\ge 0$,
\begin{equation}\label{eq:aggregate}
  \begin{aligned}
    \sum_{\substack{\lambda\text{\upshape\ dominant}\\\|\lambda\|\le K}}
    \sum_{|j|\le N} & e_\lambda\,\dim_{\Q_p}\Hom_\Lambda(M,E_\lambda\otimes\chi^j)\,\\
    &\le C_M\bigl((N+1)(K+1)^{D-1}+(K+1)^D\bigr).
  \end{aligned}
\end{equation}
The constant may depend on $g,p$, the fixed norm on weights, and $M$, but not on $K,N$.
\end{proposition}

We use left modules throughout. For a nonzero element $\delta$ of a left Ore domain,
$\Lambda\delta$ is the left ideal it generates. Thus
\[
  \Hom_\Lambda(\Lambda/\Lambda\delta,W)\simeq\ker(\delta:W\longrightarrow W).
\]

\subsection{An injective completed-enveloping map}

Let
\[
  \fs_{\Z_p}=\Lie(\Sp_{2g,\Z_p}),\qquad
  \fa=\fs_{\Z_p}\oplus\Z_p z,\qquad U_0=U_{\Z_p}(\fa).
\]
Here $z$ acts on the character $\chi^j$ as the integer $j$. Define
\[
  A_0=\varprojlim_r U_0/p^rU_0,\qquad A=A_0[1/p].
\]
An element of $A_0$ is an ordered PBW series whose coefficients tend to zero $p$-adically.
In particular,
\begin{equation}\label{eq:mod-p}
  A_0/pA_0\simeq U_{\F_p}(\fs_{\F_p})[z].
\end{equation}

\begin{lemma}\label{lem:completion}
There is an injective algebra homomorphism
\[
  \iota:\Lambda\longrightarrow A
\]
which carries $\Lambda_0$ into $A_0$. Its action on each algebraic representation
$E_\lambda\otimes\chi^j$ agrees with the usual action of its restriction to $\cG$.
\end{lemma}

\begin{proof}
We recall the ordered-coordinate input for a uniform group algebra. If
$g_1,\ldots,g_{D+1}$ is an ordered minimal generating set of $\cG$ and $b_i=g_i-1$, then
every element of $\Lambda_0$ has a unique expansion
\begin{equation}\label{eq:ordered-coordinates}
  f=\sum_{\alpha\in\N^{D+1}} a_\alpha b_1^{\alpha_1}\cdots b_{D+1}^{\alpha_{D+1}},
  \qquad a_\alpha\in\Z_p.
\end{equation}
The coefficients in this expansion need not tend to zero. This standard uniform-group
description and the corresponding completion construction are discussed
in~\cite[\S\S10.3--10.4]{ardakov-wadsley}.

Choose an ordered integral basis $x_1,\ldots,x_{D+1}$ of $\fa$. Since $\log\cG=p\fa$, we
may take $g_i=\exp(px_i)$. The exponential series converges in $A_0$ on $p\fa$, and the
Campbell--Hausdorff identity gives a homomorphism from $\cG$ to $A_0^\times$. It sends
\[
  b_i\longmapsto\exp(px_i)-1\in pA_0.
\]
Consequently \eqref{eq:ordered-coordinates} has a convergent image in $A_0$, and gives a
homomorphism $\Lambda_0\to A_0$.

We check injectivity explicitly. Because $p$ is odd,
\[
  \exp(px_i)-1\equiv px_i\pmod{p^2A_0}.
\]
For the ordered multi-index monomials this implies
\begin{equation}\label{eq:pbw-congruence}
  \iota(b^\alpha)\equiv p^{|\alpha|}x^\alpha\pmod{p^{|\alpha|+1}A_0}.
\end{equation}
No reordering is used in this congruence. For $f\ne 0$, let
\[
  q=\min_{a_\alpha\ne 0}\bigl(v_p(a_\alpha)+|\alpha|\bigr).
\]
Only finitely many multi-indices attain this minimum, since $|\alpha|\le q$ for all of
them. Dividing the image by $p^q$ and reducing modulo $p$ gives
\[
  p^{-q}\iota(f)\bmod p=
  \sum_{v_p(a_\alpha)+|\alpha|=q}\overline{p^{-v_p(a_\alpha)}a_\alpha}\,\overline{x}^\alpha.
\]
Every displayed coefficient is nonzero, and the distinct ordered PBW monomials are
linearly independent in \eqref{eq:mod-p}. Thus this is a nonzero polynomial. It follows
that $\iota(f)\ne 0$. Inverting $p$ proves injectivity on $\Lambda$.

Each $E_\lambda$ has a lattice stable under the integral Chevalley Lie algebra, and the
scalar character $\chi^j$ has its evident integral lattice. On their tensor product the
$U_0$-action extends continuously to $A_0$. For $x\in p\fa$, the action of $\exp(x)$ is the
exponential of the infinitesimal action. It therefore agrees with the algebraic group
action. The agreement extends from group elements to $\Lambda$.
\end{proof}

\begin{remark}\label{rem:completion}
The proof uses injectivity of $\Lambda\to A$, not faithful flatness. The latter is not a
property of this particular completion in general. No assertion that a nonzero module
survives this completion will be needed. Only finitely many nonzero annihilating elements
are transferred.
\end{remark}

\subsection{Integral image orders for a rectangular family}

Fix an ordered Chevalley basis of $\fs_{\Z_p}$: root vectors together with an integral
toral basis. For $L,Q\ge 0$, let $F_{L,Q}U_0$ be the span of its PBW monomials with total
degree at most $L$ in $\fs_{\Z_p}$ and degree at most $Q$ in $z$. This is a bifiltration:
\[
  (F_{L,Q}U_0)(F_{L',Q'}U_0)\subset F_{L+L',Q+Q'}U_0.
\]

For every pair $(\lambda,j)$ in the window $\|\lambda\|\le K,\ |j|\le N$, choose a
$\fa$-stable lattice $\cE_{\lambda,j}$ in $E_\lambda\otimes\chi^j$. Define the actual integral
image
\[
  B_{K,N}=\operatorname{image}\left(
  U_0\longrightarrow\bigoplus_{\substack{\|\lambda\|\le K\\|j|\le N}}
  \End_{\Z_p}(\cE_{\lambda,j})\right).
\]

\begin{lemma}[Integral PBW cutoff]\label{lem:integral-pbw}
There is a constant $c_g$, independent of $K,N$, such that
\begin{equation}\label{eq:pbw-cutoff}
  F_{L,Q}U_0\twoheadrightarrow B_{K,N},\qquad L=\lceil c_g(K+1)\rceil,\quad Q=2N.
\end{equation}
Moreover $B_{K,N}$ is a finite free $\Z_p$-module, the image of $A_0$ is also $B_{K,N}$,
and
\begin{equation}\label{eq:rational-image}
  B_{K,N}[1/p]=\bigoplus_{\substack{\|\lambda\|\le K\\|j|\le N}}
  \End_{\Q_p}(E_\lambda\otimes\chi^j).
\end{equation}
\end{lemma}

\begin{proof}
The weights of $E_\lambda$ lie in the convex hull of the Weyl orbit of $\lambda$. Thus
their values on each of the finitely many chosen toral generators are integers of
absolute value at most $c(K+1)$, where $c$ depends only on $g$ and the chosen weight
norm. Every such toral generator $h$ consequently satisfies on the entire family the
monic integral relation
\[
  \prod_{\substack{a\in\Z\\|a|\le\lceil c(K+1)\rceil}}(h-a)=0.
\]
The same weight bound bounds the length of every root string. Each root vector therefore
satisfies a nilpotence relation $x^r=0$, with $r\le c'(K+1)$, uniformly in the family.
Finally, $z$ satisfies the monic relation
\[
  \prod_{j=-N}^N(z-j)=0.
\]

These are simultaneous identities on all the lattices in the family. In an ordered PBW
monomial, replace every excessive power of a single generator by its monic relation. All
coefficients remain integral, and all remaining factors stay in their original order. The
resulting exponents in each of the $D$ symplectic generators are $O_g(K+1)$, and the
exponent of $z$ is at most $2N$. This proves \eqref{eq:pbw-cutoff} after increasing $c_g$.

The image $B_{K,N}$ is a submodule of a finite free $\Z_p$-module and is itself finite
free. It is closed in the ambient finite matrix algebra and is complete for its $p$-adic
topology. Since $U_0$ is dense in $A_0$, continuity shows that the latter has precisely
the same image.

Over $\Q_p$, the representations $E_\lambda\otimes\chi^j$ in the window are pairwise
nonisomorphic absolutely irreducible modules for $U_{\Q_p}(\fa_{\Q_p})$. Their
endomorphism rings as modules are $\Q_p$. The finite-dimensional form of the density
theorem gives the full matrix algebra on each one. Their annihilators are distinct maximal
two-sided ideals: if two such annihilators agreed, the corresponding full matrix algebra
would have two nonisomorphic simple modules, which is impossible. The Chinese remainder
theorem for these finitely many comaximal ideals gives their full product. This proves
\eqref{eq:rational-image}.
\end{proof}

\begin{remark}\label{rem:image-order}
It is essential to use $B_{K,N}$ itself. It need not be saturated in the displayed
integral matrix algebra. In particular, $B_{K,N}/pB_{K,N}$ must not be identified with
the image of the enveloping algebra on $\bigoplus_{\lambda,j}\cE_{\lambda,j}/p\cE_{\lambda,j}$.
The rational image statement \eqref{eq:rational-image} does not justify such an
identification.
\end{remark}

\subsection{A mixed PBW quotient bound}

Write
\[
  \Ubar=U_{\F_p}(\fs_{\F_p})[z]
\]
and equip it with the bifiltration just defined. PBW gives
\begin{equation}\label{eq:pbw-dimension}
  \dim_{\F_p}F_{L,Q}\Ubar=(Q+1)\binom{L+D}{D}.
\end{equation}
For a quotient of $\Ubar$, the notation $F_{L,Q}$ will mean the image of this subspace.

\begin{lemma}\label{lem:pbw-quotient}
For a fixed nonzero $\eta\in \Ubar$, one has
\begin{equation}\label{eq:pbw-quotient}
  \dim_{\F_p}F_{L,Q}(\Ubar/\Ubar\eta)\ll_\eta (Q+1)(L+1)^{D-1}+(L+1)^D.
\end{equation}
\end{lemma}

\begin{proof}
Let $a$ be the largest symplectic PBW degree of a monomial occurring in $\eta$, and $b$
its largest $z$-degree. These maxima need not occur in the same monomial. The ordinary
PBW associated graded algebra of $\Ubar$ is a polynomial ring. Hence $\Ubar$ is a domain,
including in characteristic $p$.

For $L\ge a,\ Q\ge b$, right multiplication by $\eta$ therefore injects
\[
  F_{L-a,Q-b}\Ubar\longrightarrow F_{L,Q}\Ubar.
\]
Its image is killed in the quotient. Consequently
\begin{equation}\label{eq:pbw-subtraction}
  \begin{aligned}
    \dim F_{L,Q}(\Ubar/\Ubar\eta)
      &\le (Q+1)\binom{L+D}{D}-(Q-b+1)\binom{L-a+D}{D}\\
      &=(Q+1)\left(\binom{L+D}{D}-\binom{L-a+D}{D}\right)
        +b\binom{L-a+D}{D}\\
      &\ll_\eta (Q+1)(L+1)^{D-1}+(L+1)^D.
  \end{aligned}
\end{equation}
The cases $L<a$ or $Q<b$ follow from \eqref{eq:pbw-dimension}, after increasing the
implied constant. For example, if $Q<b$, then $Q$ is bounded in terms of $\eta$, and the
second term on the right suffices.
\end{proof}

\subsection{Proof of the aggregate estimate}

\begin{proof}[Proof of Proposition \ref{prop:aggregate}]
The Iwasawa algebra $\Lambda$ of a uniform group is a noetherian Ore domain. If
$m_1,\ldots,m_r$ generate its torsion module $M$, each $m_i$ is killed by some nonzero
$\delta_i\in\Lambda$. Hence
\[
  \bigoplus_{i=1}^{r}\Lambda/\Lambda\delta_i\twoheadrightarrow M,\qquad
  \dim\Hom_\Lambda(M,W)\le\sum_{i=1}^r\dim\ker(\delta_i\mid W).
\]
It is enough to prove the assertion for one fixed nonzero $\delta\in\Lambda$.

By Lemma \ref{lem:completion}, $\iota(\delta)\ne 0$ in $A$. Multiplying by a nonzero scalar does not
change any of its kernels. We may therefore normalize its image so that
\[
  \Delta\in A_0\setminus pA_0.
\]
Its reduction
\[
  \overline{\Delta}\in A_0/pA_0=\Ubar
\]
is a nonzero finite PBW polynomial. This normalization and this polynomial are fixed
independently of $K,N$.

Let $B=B_{K,N}$. Lemma \ref{lem:integral-pbw} shows that $\Delta$ has an image $\Delta_B\in B$.
Form the finite $\Z_p$-module
\[
  C=B/B\Delta_B.
\]
Over $\Q_p$, \eqref{eq:rational-image} identifies $B$ with a sum of full matrix algebras. For a
$d$-dimensional vector space $W$, right multiplication by an operator $T$ on $\End(W)$
has image of dimension $d\rank T$; equivalently, its cokernel has dimension
$d\dim\ker T$. It follows that
\begin{equation}\label{eq:rank-cokernel}
  \rank_{\Z_p} C=\sum_{\substack{\|\lambda\|\le K\\|j|\le N}}
  e_\lambda\dim\ker\bigl(\delta:E_\lambda\otimes\chi^j
  \longrightarrow E_\lambda\otimes\chi^j\bigr).
\end{equation}

The elementary structure theorem for a finite module over $\Z_p$ gives
\[
  \rank_{\Z_p} C\le\dim_{\F_p} C/pC.
\]
Reduction of $A_0\to B$ gives a surjection
\[
  \Ubar/\Ubar\overline{\Delta}\twoheadrightarrow B/(B\Delta_B+pB)=C/pC.
\]
By \eqref{eq:pbw-cutoff}, its restriction to the image of $F_{L,Q}\Ubar$, with
$L=\lceil c_g(K+1)\rceil,\ Q=2N$, is still surjective. Applying Lemma \ref{lem:pbw-quotient}
yields
\[
  \begin{aligned}
    \rank_{\Z_p} C&\le\dim_{\F_p}F_{L,Q}(\Ubar/\Ubar\overline{\Delta})\\
      &\ll_\delta (N+1)(K+1)^{D-1}+(K+1)^D.
  \end{aligned}
\]
Together with \eqref{eq:rank-cokernel}, this proves the required bound for a fixed
annihilator. Summing over the finite generating set proves \eqref{eq:aggregate}.
\end{proof}

\begin{remark}\label{rem:two-terms}
The two terms in \eqref{eq:aggregate} have separate roles. In the reduction $\overline{\Delta}$,
a positive degree in the symplectic variables saves one power of $K$, while a relation
only in the scalar variable saves a power of $N$. No nonvanishing assertion after each
individual central specialization is used. Nor is a common two-sided annihilator of $M$
required.
\end{remark}

\subsection{Transfer from a closed subgroup}

We now explain why the actual Galois image need not itself be reductive or open in $\cG$.

\begin{proposition}[Closed-subgroup transfer]\label{prop:subgroup}
Let $\Gamma\subset\cG$ be a closed uniform subgroup, and write
$\Lambda_\Gamma=\Z_p[[\Gamma]][1/p]$. Let $M$ be a finitely generated torsion left
$\Lambda_\Gamma$-module. There is a fixed finitely generated torsion left $\Lambda$-module
$P$ such that every finite-dimensional $\Lambda$-module $W$ satisfies
\begin{equation}\label{eq:subgroup}
  \dim\Hom_{\Lambda_\Gamma}(M,W)\le\dim\Hom_\Lambda(P,W).
\end{equation}
In particular, the left side of \eqref{eq:aggregate}, with $\Hom_{\Lambda_\Gamma}(M,\cdot)$
in place of $\Hom_\Lambda(M,\cdot)$, satisfies the same bound with a constant depending on
$M$ and the fixed inclusion.
\end{proposition}

\begin{proof}
First there is an injection
\begin{equation}\label{eq:group-algebra-injection}
  \Lambda_\Gamma\hookrightarrow\Lambda.
\end{equation}
For an open normal subgroup $U$ of $\cG$, the natural map
\[
  \Z_p[\Gamma/(\Gamma\cap U)]\longrightarrow\Z_p[\cG/U]
\]
is injective, since its basis is a subset of the target basis. As $\Gamma$ is closed, the
intersections $\Gamma\cap U$ induce its profinite topology. Taking inverse limits proves
the integral version of \eqref{eq:group-algebra-injection}; inverting $p$ preserves
injectivity.

Choose generators $m_1,\ldots,m_r$ of $M$, with nonzero annihilators
$\delta_i\in\Lambda_\Gamma$. Their images in $\Lambda$ remain nonzero by
\eqref{eq:group-algebra-injection}. Put
\[
  P=\bigoplus_{i=1}^r\Lambda/\Lambda\delta_i.
\]
This is finitely generated and torsion over $\Lambda$. Indeed, each nonzero $\delta_i$
becomes invertible in its Ore skew field, so each displayed cyclic quotient has rank zero.

Evaluation on the generators is an injection
\[
  \Hom_{\Lambda_\Gamma}(M,W)\hookrightarrow\bigoplus_{i=1}^{r}\ker(\delta_i\mid W).
\]
The direct sum on the right is $\Hom_\Lambda(P,W)$, proving \eqref{eq:subgroup}.
Proposition \ref{prop:aggregate} applied to $P$ gives the final assertion.
\end{proof}

\begin{remark}[Ordinary induction]\label{rem:induction}
One may equivalently use $\Lambda\otimes_{\Lambda_\Gamma} M$. This algebraic tensor
product is a quotient of $P$, and hence is finitely generated torsion. Ordinary
adjunction gives
\[
  \Hom_\Lambda(\Lambda\otimes_{\Lambda_\Gamma} M,W)
  \simeq\Hom_{\Lambda_\Gamma}(M,W).
\]
The proof above avoids introducing a topology on this induced module. It requires
neither a completed induction functor nor a flatness assertion for the subgroup
inclusion.
\end{remark}

\begin{remark}[Application to the graded surface Lie algebra]\label{rem:graded}
For a symplectic space $H$, the relation line $\Q_p\omega\subset\bigwedge^2H$ is stable
under $\GSp(H)$ and transforms by its multiplier $\nu$. Consequently
\[
  \Lie(H)/(\omega)
\]
and all of its homogeneous pieces have canonical algebraic $\GSp(H)$-actions. The
representations $V_n^*\otimes\nu$ therefore extend from the actual Galois image to the
ambient group used here. Their scalar character is $\chi^{2-n}$. Proposition
\ref{prop:subgroup} transfers the requisite Hom bounds without asserting that the actual
Galois representation is semisimple. The arithmetic module remains defined over its
actual Galois image; only its finitely many annihilators are used in the ambient group
algebra.
\end{remark}

\section{Characters and concentration for the symplectic surface Lie algebra}
\label{sec:characters}

This section supplies the representation-theoretic estimates used in the proposed
argument. They concern the standard representation of the abstract algebraic group
$\Sp_{2g}$, with $g\ge 2$. In particular, using these estimates for an arithmetic
representation requires no assertion that its Galois image is reductive. The connection
with the graded Lie algebra of a surface group is classical; the algebra calculation
needed here is included in full.\footnote{For the classical one-relator identification,
see J.~P. Labute, \emph{On the descending central series of groups with a single defining
relation}, Journal of Algebra \textbf{14} (1970), 16--23,
doi:10.1016/0021-8693(70)90130-4.
The character and concentration calculations below do not require a further theorem from
that paper.}

Let $H$ be the standard $2g$-dimensional symplectic vector space in characteristic zero.
Choose a symplectic basis $x_1,y_1,\ldots,x_g,y_g$, and put
\begin{equation}\label{eq:surface-lie}
  L=\Lie(H)/(\omega),\qquad \omega=\sum_{i=1}^g[x_i,y_i],\qquad
  V_n=L_n,\qquad d_n=\dim V_n.
\end{equation}
Here $\Lie(H)$ denotes the free graded Lie algebra with $H$ in degree one, and $(\omega)$
denotes the Lie ideal generated by $\omega$. Throughout this section set
\[
  S=\Sp_{2g},\qquad D=\dim S=g(2g+1),\qquad \lambda=g+\sqrt{g^2-1}>1.
\]
Over a splitting field, write
\[
  V_n=\bigoplus_\alpha E_\alpha^{\oplus m_{n,\alpha}},
\]
where $E_\alpha$ is the irreducible representation of dominant highest weight $\alpha$.
Constants in this section may depend on $g$, but are independent of $n$, $\alpha$, and
the cutoff $K$.

\subsection{The equivariant Hilbert series and the Witt formula}

\begin{lemma}[The quadratic resolution]\label{lem:quadratic}
Let $A=U(L)$. There is an exact sequence of graded, $S$-equivariant left $A$-modules
\begin{equation}\label{eq:quadratic}
  0\longrightarrow A(-2)\xrightarrow{\ d_2\ } A(-1)\otimes H
  \xrightarrow{\ d_1\ } A\xrightarrow{\ \varepsilon\ } \C\longrightarrow 0.
\end{equation}
Consequently, for every $s\in S(\C)$,
\begin{equation}\label{eq:trace-series}
  \sum_{n\ge 0}\tr(s\mid A_n)t^n=\frac{1}{1-\chi_H(s)t+t^2}.
\end{equation}
The same statements hold over every field of characteristic zero.
\end{lemma}

\begin{proof}
The universal property of the enveloping algebra gives
\[
  A=T(H)\Big/\left(\sum_{i=1}^g(x_i y_i-y_i x_i)\right).
\]
Order words first by length and then lexicographically, with $x_1$ larger than every
other letter. Orient the relation as the reduction
\[
  x_1y_1\longmapsto y_1x_1-\sum_{i=2}^g(x_i y_i-y_i x_i).
\]
Every word on the right is smaller than $x_1y_1$. Thus reductions terminate in each fixed
degree. The leading word $x_1y_1$ has no proper self-overlap, since its last letter differs
from its first. Two simultaneous reducible occurrences therefore occupy disjoint pairs of
positions; reducing those two occurrences in either order gives the same linear
combination. Induction in the word order now gives confluence. Equivalently, this is the
elementary one-relation instance of the noncommutative diamond lemma. The words not
containing $x_1y_1$ consequently form a basis of $A$.

Let $a_n=\dim A_n$, with $a_0=1$ and $a_1=2g$. Appending a letter to a normal word produces
every normal word of the next degree, except that one cannot append $y_1$ to a word ending
in $x_1$. Appending $x_1$ is always allowed. Thus there are exactly $a_{n-2}$ normal words
of degree $n-1$ ending in $x_1$, and
\[
  a_n=2ga_{n-1}-a_{n-2}\qquad(n\ge 2).
\]
Define
\[
  d_1(a\otimes h)=ah,\qquad d_2(a)=\sum_{i=1}^{g}(ax_i\otimes y_i-ay_i\otimes x_i).
\]
The composite $d_1d_2$ vanishes. The coefficient of $y_1$ in $d_2(a)$ is $ax_1$. Right
multiplication by $x_1$ takes distinct normal words to distinct normal words, so it is
injective. Hence $d_2$ is injective. Multiplication $A_{n-1}\otimes H\longrightarrow A_n$
is surjective for $n\ge 1$. Its kernel has dimension $2ga_{n-1}-a_n=a_{n-2}$ for $n\ge 2$,
exactly the dimension of the image of $d_2$. In degree one the kernel is zero. This proves
exactness.

The tensor $\sum_i(x_i\otimes y_i-y_i\otimes x_i)$ is $S$-invariant. The maps above,
including the copy of the trivial representation in degree two, are therefore
$S$-equivariant. Taking graded traces in the exact sequence proves
\eqref{eq:trace-series}. The normal-word and exactness arguments work over the original
characteristic-zero field as well. For $\GSp_{2g}$, the same resolution is equivariant
after replacing its first term by $A(-2)\otimes\nu$, where $\nu$ is the multiplier
character. Thus for a similitude $s$ the denominator becomes $1-\chi_H(s)t+\nu(s)t^2$.
We will use this form for complex conjugation.
\end{proof}

For an indeterminate $x$, define polynomials $B_n(x)$ by
\[
  B_0(x)=2,\qquad B_1(x)=x,\qquad B_n(x)=xB_{n-1}(x)-B_{n-2}(x).
\]
If $a+a^{-1}=x$, then $B_n(x)=a^n+a^{-n}$, including at repeated roots. Write
$B_n(s)=B_n(\chi_H(s))$. This notation does not involve choosing one of the two roots.

\begin{lemma}[Equivariant Witt identities]\label{lem:witt}
For $n\ge 1$ and $s\in S(\C)$ one has
\begin{align}
  B_n(s)&=\sum_{d\mid n}d\,\chi_{V_d}(s^{n/d}),\label{eq:witt-forward}\\
  n\chi_{V_n}(s)&=\sum_{r\mid n}\mu(r)B_{n/r}(s^r),\label{eq:witt-inverse}
\end{align}
where $\mu$ is the M\"obius function. In particular,
\begin{equation}\label{eq:dimension-asymptotic}
  \begin{aligned}
    d_n&=\frac1n\sum_{r\mid n}\mu(r)\left(\lambda^{n/r}+\lambda^{-n/r}\right)\\
       &=\frac{\lambda^n}{n}+O_g\left(\frac{\tau(n)\lambda^{n/2}}{n}\right),
  \end{aligned}
\end{equation}
where $\tau(n)$ is the number of positive divisors of $n$. There are positive constants
$c_g,C_g$ such that
\begin{equation}\label{eq:dimension-growth}
  c_g\frac{\lambda^n}{n}\le d_n\le C_g\frac{\lambda^n}{n}\qquad(n\ge 1).
\end{equation}
\end{lemma}

\begin{proof}
The equivariant Poincar\'e--Birkhoff--Witt symmetrization identifies $U(L)$ with
$\Sym(L)$ as graded $S$-representations. Taking the formal logarithm of its graded
character gives
\[
  \log\left(\sum_{n\ge 0}\tr(s\mid A_n)t^n\right)
  =\sum_{k\ge 1}\frac1k\sum_{d\ge 1}\chi_{V_d}(s^k)t^{dk}.
\]
Each coefficient involves only finitely many terms. On the other hand,
\eqref{eq:trace-series} and the recurrence defining $B_n$ give
\[
  -\log(1-\chi_H(s)t+t^2)=\sum_{n\ge 1}\frac{B_n(s)}{n}t^n.
\]
Comparison of coefficients proves \eqref{eq:witt-forward}. For completeness, applying the
sum on the right of \eqref{eq:witt-inverse} to \eqref{eq:witt-forward} yields
\[
  \sum_{d\mid n}d\,\chi_{V_d}(s^{n/d})\sum_{r\mid n/d}\mu(r)=n\chi_{V_n}(s),
\]
which proves the inversion formula with the power operations in the correct places.

At $s=1$, the two roots are $\lambda$ and $\lambda^{-1}$. Each proper divisor term,
indexed by $r\ge 2$, has absolute value at most $2\lambda^{n/2}$. The remaining term
$\lambda^{-n}$ is absorbed by the displayed error. This proves \eqref{eq:dimension-asymptotic}.
The error is $o(\lambda^n/n)$, since $\tau(n)\le n$. Also $d_n>0$ in every degree:
sending $x_1,x_2$ to two free Lie generators and every $y_i$ and remaining $x_i$ to zero
gives a surjection from $L$ onto the free Lie algebra on two generators. The element
$\operatorname{ad}(x_1)^{n-1}x_2$ there is nonzero, as its tensor expansion contains
$x_1^{n-1}x_2$ with coefficient one. Enlarging the constants for the finitely many small
degrees proves \eqref{eq:dimension-growth}.
\end{proof}

\subsection{A compact-group estimate in the full group dimension}

Let $S_c=\USp(2g)$, equipped with Haar probability measure. It has real dimension
$D=g(2g+1)$. Its defining matrices are unitary, and their eigenvalues occur in reciprocal
pairs; hence $\chi_H$ is real-valued on $S_c$.

\begin{lemma}[Isolated spectral maxima and a Gaussian integral]\label{lem:gaussian-integral}
There is a constant $C_g$ such that, for every $n\ge 1$,
\begin{equation}\label{eq:gaussian-integral}
  \int_{S_c}|B_n(s)|\,ds\le C_g\lambda^n n^{-D/2}.
\end{equation}
Consequently,
\begin{equation}\label{eq:character-integral}
  \int_{S_c}|\chi_{V_n}(s)|\,ds\le C_g d_n n^{-D/2}.
\end{equation}
\end{lemma}

\begin{proof}
Since all eigenvalues of $s$ have modulus one, $|\chi_H(s)|\le 2g$. Equality in the
triangle inequality forces all eigenvalues to be the same. A unitary matrix is
diagonalizable, so $s$ is scalar. A scalar preserving the symplectic form is $1$ or $-1$.
The equality set is therefore exactly $\{I,-I\}$.

On the compact Lie algebra $\fs_c$ use the positive definite norm
\[
  \|X\|^2=-\tr(X^2).
\]
It is positive definite because $X$ is skew-Hermitian; the defining representation is
faithful. Also $\tr(X)=0$. Taylor expansion in exponential coordinates gives
\[
  \chi_H(\exp X)=2g-\tfrac12\|X\|^2+O_g(\|X\|^3).
\]
For sufficiently small $\|X\|$, this trace is positive, and hence
\begin{equation}\label{eq:quadratic-maximum}
  \tfrac14\|X\|^2\le 2g-|\chi_H(\pm\exp X)|\le\tfrac34\|X\|^2.
\end{equation}
This verifies the nondegenerate quadratic maximum in all $D$ real tangent directions of
the group. Exponential coordinates are coordinates on the group near the two central
points; no quotient by conjugation is taken.

For real $x$, $|x|\le 2g$, put
\[
  r(x)=
  \begin{cases}
    1, & |x|\le 2,\\[2pt]
    (|x|+\sqrt{x^2-4})/2, & 2<|x|\le 2g.
  \end{cases}
\]
The two roots of $a+a^{-1}=x$ have modulus at most $r(x)$, so $|B_n(x)|\le 2r(x)^n$. This
bound includes $x=\pm2$. The function $r$ is continuous, $r(\pm2g)=\lambda$, and near
$y=2g$
\[
  \frac{d}{dy}\log\left(\frac{y+\sqrt{y^2-4}}{2}\right)
  =\frac{1}{\sqrt{y^2-4}}>0.
\]
It follows from \eqref{eq:quadratic-maximum}, after shrinking the two coordinate
neighborhoods, that
\[
  r(\chi_H(\pm\exp X))\le\lambda\exp(-c_g\|X\|^2)
\]
for a fixed $c_g>0$. The smooth Haar densities in those coordinates are bounded above.
Integration there is consequently bounded by
\[
  C_g\lambda^n\int_{\R^D}\exp(-c_g n\|X\|^2)\,dX\le C_g\lambda^n n^{-D/2}.
\]
On the complement of these neighborhoods, compactness and the isolated equality set give
$r(\chi_H(s))\le\rho_g<\lambda$. Its contribution is at most $2\rho_g^n$, which is absorbed
by the same bound. This proves \eqref{eq:gaussian-integral}.

For the proper-divisor terms in \eqref{eq:witt-inverse}, it is enough to use the pointwise
estimate $|B_{n/r}(s^r)|\le 2\lambda^{n/r}\le 2\lambda^{n/2}$ for $r\ge 2$. There is no need
to study the possibly nonisolated preimages of $\{I,-I\}$ under $s\mapsto s^r$. Thus
\[
  \int_{S_c}|\chi_{V_n}(s)|\,ds
  \le C_g\frac{\lambda^n}{n}n^{-D/2}+\frac{2\tau(n)}{n}\lambda^{n/2}.
\]
The second term is absorbed into the first uniformly in $n$, since
$\tau(n)n^{D/2}\lambda^{-n/2}$ is bounded. Finally use \eqref{eq:dimension-growth}.
\end{proof}

\begin{proposition}[Uniform multiplicity bound]\label{prop:uniform-multiplicity}
For all $n\ge 1$ and all dominant weights $\alpha$,
\begin{equation}\label{eq:uniform-multiplicity}
  \frac{m_{n,\alpha}}{d_n\dim E_\alpha}\le C_g n^{-D/2},\qquad D=g(2g+1).
\end{equation}
\end{proposition}

\begin{proof}
Character orthogonality on $S_c$ gives
\[
  m_{n,\alpha}=\int_{S_c}\chi_{V_n}(s)\overline{\chi_{E_\alpha}(s)}\,ds.
\]
The restriction of $E_\alpha$ to $S_c$ is unitary after choosing an invariant Hermitian
form, so $|\chi_{E_\alpha}(s)|\le\dim E_\alpha$. Apply \eqref{eq:character-integral}.
\end{proof}

\subsection{A Gaussian tail for highest weights}

Use the standard type-$C_g$ coordinates, in which the weights of $H$ are
$\pm e_1,\ldots,\pm e_g$. A dominant highest weight is an integer vector
\[
  \alpha=(\alpha_1,\ldots,\alpha_g),\qquad \alpha_1\ge\cdots\ge\alpha_g\ge 0.
\]
In the following statements $\|\alpha\|$ is the Euclidean norm in these coordinates.
Changing this fixed norm only changes the constants.

\begin{proposition}[Dimension-weighted highest-weight tail]\label{prop:weight-tail}
For every $n\ge 1$ and every real $K\ge 0$,
\begin{equation}\label{eq:weight-tail}
  \sum_{\|\alpha\|>K}\frac{m_{n,\alpha}\dim E_\alpha}{d_n}
  \le C_g(1+n)^{g^2}\exp\left(-\frac{K^2}{4gn}\right).
\end{equation}
The sum is zero when $K\ge n$. Thus the Gaussian assertion uses a moment parameter in a
fixed bounded interval throughout its entire nonempty range.
\end{proposition}

\begin{proof}
The free Lie algebra embeds into the tensor algebra, and $V_n$ is a quotient of its
degree-$n$ part. Every weight of $V_n$ is therefore a weight of $H^{\otimes n}$. Such a
weight is a sum of $n$ vectors from $\{\pm e_i\}$ and has $\ell^1$ norm at most $n$. In
particular, a highest weight occurring in $V_n$ satisfies
\begin{equation}\label{eq:weight-support}
  \sum_{i=1}^g\alpha_i\le n,\qquad \|\alpha\|\le n,\qquad
  \alpha_1\ge\|\alpha\|/\sqrt g.
\end{equation}
Weyl's dimension formula in these coordinates is
\[
  \begin{aligned}
    \dim E_\alpha
      &=\prod_{i=1}^g\frac{\alpha_i+g-i+1}{g-i+1}\\
      &\quad\cdot\prod_{1\le i<j\le g}
      \frac{(\alpha_i-\alpha_j+j-i)(\alpha_i+\alpha_j+2g-i-j+2)}
           {(j-i)(2g-i-j+2)}.
  \end{aligned}
\]
It contains $g^2$ linear numerator factors. By \eqref{eq:weight-support}, each is bounded
by a constant depending on $g$ times $1+n$. Hence, for every constituent of $V_n$,
\begin{equation}\label{eq:weyl-bound}
  \dim E_\alpha\le C_g(1+n)^{g^2}.
\end{equation}

Let $s_u$ be the positive real diagonal torus element acting on $x_1,y_1$ by $e^u,e^{-u}$,
and trivially on the other basis vectors. Then
\[
  \chi_H(s_u)=2g-2+2\cosh u.
\]
Every weight eigenvalue of $s_u$ in a rational representation is positive. All terms in
the non-inverted identity \eqref{eq:witt-forward} are therefore nonnegative. Its term
with $d=n$ gives
\[
  n\chi_{V_n}(s_u)\le B_n(s_u).
\]
The larger root is $a(u)>1$, with
\[
  \log a(u)=\operatorname{arcosh}(g-1+\cosh u),\qquad a(0)=\lambda.
\]
For $0\le u\le 1$, direct differentiation gives
\[
  \frac{d}{du}\log a(u)=\frac{\sinh u}{\sqrt{(g-1+\cosh u)^2-1}}
    \le\frac{u\cosh 1}{\sqrt{g^2-1}}.
\]
Since $g\ge 2$, integration shows
\[
  0\le\log a(u)-\log\lambda\le\frac{\cosh 1}{2\sqrt{g^2-1}}u^2\le u^2.
\]
Together with $B_n(s_u)=a(u)^n+a(u)^{-n}\le 2a(u)^n$ and
\eqref{eq:dimension-growth}, this proves the positive moment bound
\begin{equation}\label{eq:moment}
  \frac{\chi_{V_n}(s_u)}{d_n}\le C_g\exp(nu^2)\qquad(0\le u\le 1).
\end{equation}
Using the non-inverted identity here avoids any cancellation from the M\"obius function.

Suppose first that $0\le K\le n$. For every highest weight in the tail, its
highest-weight vector contributes the positive term $e^{u\alpha_1}$ to
$\chi_{E_\alpha}(s_u)$. By \eqref{eq:weight-support}, this term is at least
$e^{uK/\sqrt g}$. Positivity of all other weight terms gives
\[
  \sum_{\|\alpha\|>K}m_{n,\alpha}\le e^{-uK/\sqrt g}\chi_{V_n}(s_u).
\]
Multiplying by the uniform dimension bound \eqref{eq:weyl-bound} and applying
\eqref{eq:moment} therefore yields
\[
  \sum_{\|\alpha\|>K}\frac{m_{n,\alpha}\dim E_\alpha}{d_n}
  \le C_g(1+n)^{g^2}\exp(nu^2-uK/\sqrt g).
\]
Choose $u=K/(2\sqrt g\,n)$. Because $K\le n$, this lies in $[0,1/(2\sqrt g)]\subset[0,1]$,
exactly the interval where the moment bound has been proved. The exponent becomes
$-K^2/(4gn)$. If $K>n$, the sum is zero by \eqref{eq:weight-support}; this also proves
the stated inequality in that range.
\end{proof}

\begin{corollary}[A dyadic cutoff]\label{cor:dyadic-cutoff}
For integers $N\ge 2$, put
\[
  K_N=\left\lceil\sqrt N\log N\right\rceil.
\]
Uniformly for $N\le n<2N$,
\begin{align}
  \frac{m_{n,\alpha}}{d_n}&\le C_g N^{-D/2}\dim E_\alpha,\label{eq:dyadic-multiplicity}\\
  \sum_{\|\alpha\|>K_N}\frac{m_{n,\alpha}\dim E_\alpha}{d_n}
    &\le C_gN^{g^2}\exp\left(-\frac{(\log N)^2}{8g}\right).\label{eq:dyadic-tail}
\end{align}
In particular, the second expression is $o(N^{-A})$ for each fixed $A>0$.
\end{corollary}

\begin{proof}
The first bound follows from Proposition \ref{prop:uniform-multiplicity} and $n\ge N$.
For the second, use $(1+n)^{g^2}\le (2N)^{g^2}$ and
$K_N^2/n\ge(\log N)^2/2$ in Proposition \ref{prop:weight-tail}. Finally, for every fixed
$A$, the quadratic negative term $-(\log N)^2/(8g)$ dominates $(A+g^2)\log N$.
\end{proof}

\begin{remark}[Duals, scalar weights, and the field of definition]\label{rem:duals}
The longest Weyl element of type $C_g$ is $-1$, so $E_\alpha^*\simeq E_\alpha$. Thus
$V_n^*$ has precisely the same highest-weight multiplicities and the same estimates.
The scalar homothety $aI$ in $\GSp_{2g}$ acts on $V_n$ by $a^n$. Writing $\nu$ for the
multiplier character, it acts on $V_n^*\otimes\nu$ by $a^{2-n}$. This is the
representation denoted $V_n^*(1)$ when the symplectic pairing has values in the Tate
line.

All multiplicities, dimensions, and character identities above are identities for the
split symplectic root datum in characteristic zero. One may therefore compute them on
the complex group and apply the resulting numerical estimates to the corresponding
algebraic representations over a $p$-adic coefficient field. This does not identify a
$p$-adic compact group with $S_c$, and it does not invoke semisimplicity of a Galois
representation. The separate passage from these estimates to Iwasawa-module bounds
remains part of the proposed argument and is not a consequence of this section alone.
\end{remark}

\section{Averaging over depth}\label{sec:averaging}

We now combine the two estimates before returning to arithmetic. Let
\[
  S=\Sp_{2g},\qquad D=g(2g+1),
\]
and write $\Gamma_0=\cG$ for the small ambient scalar--symplectic product from
Section \ref{sec:aggregate}. Write $R_0=\Z_p[[\Gamma_0]][1/p]$. Let $P$ be a fixed
finitely generated torsion $R_0$-module with $r$ generators. For a dominant symplectic
weight $\alpha$ and an integer $j$, put
\[
  a(\alpha,j)=\dim_{\Q_p}\Hom_{R_0}(P,E_\alpha\otimes\chi^j).
\]
Evaluation on a fixed set of generators gives
\begin{equation}\label{eq:trivial-multiplicity}
  a(\alpha,j)\le r\dim E_\alpha.
\end{equation}

The relation line has scalar weight two, so the degree-$n$ dual-twisted surface
representation is
\[
  W_n=\bigoplus_\alpha (E_\alpha^*\otimes\chi^{2-n})^{m_{n,\alpha}}.
\]
Use the Euclidean highest-weight norm of Section \ref{sec:characters}. It is equivalent
to the fundamental-weight norm in Proposition \ref{prop:aggregate}; rescaling the cutoff
by a fixed constant leaves that estimate unchanged. In the symplectic case all the
irreducible representations are self-dual, but writing the dual explicitly keeps track
of its origin.

\begin{proposition}[Proposed averaged multiplicity consequence]\label{prop:average}
The aggregate estimate and the surface-Lie character estimates imply
\begin{equation}\label{eq:average-ambient}
  \frac1N\sum_{N\le n<2N}\frac{\dim\Hom_{R_0}(P,W_n)}{d_n}\longrightarrow 0.
\end{equation}
If $\Gamma\subset\Gamma_0$ is closed and uniform and $M$ is a fixed finitely generated
torsion $R_\Gamma$-module, the transfer of annihilators gives
\begin{equation}\label{eq:average-subgroup}
  \frac1N\sum_{N\le n<2N}\frac{\dim\Hom_{R_\Gamma}(M,W_n)}{d_n}\longrightarrow 0.
\end{equation}
\end{proposition}

\begin{proof}
Take $K=\lceil\sqrt N\log N\rceil$. The low-weight part of the first average is at most a
constant times
\begin{align*}
  &N^{-1-D/2}\sum_{N\le n<2N}\sum_{\|\alpha\|\le K}
    \dim E_\alpha\,a(\alpha^*,2-n)\\
  &\qquad\le N^{-1-D/2}\sum_{\|\alpha\|\le K}\sum_{|j|\le 2N}
    \dim E_\alpha\,a(\alpha^*,j)\\
  &\qquad\ll_P N^{-1-D/2}\bigl(NK^{D-1}+K^D\bigr)\\
  &\qquad\ll_P N^{-1/2}(\log N)^{D-1}+N^{-1}(\log N)^D.
\end{align*}
The first inequality uses the uniform multiplicity bound
$m_{n,\alpha}/d_n\ll n^{-D/2}\dim E_\alpha$. The next uses the fact that
$n\mapsto 2-n$ is injective: a pair $(\alpha,j)$ is counted at most once in the depth
interval. Thus there is no further factor of $N$.

By \eqref{eq:trivial-multiplicity}, the high-weight part at degree $n$ is at most
\[
  r\sum_{\|\alpha\|>K}\frac{m_{n,\alpha}\dim E_\alpha}{d_n}
    \ll N^A\exp\bigl(-c'(\log N)^2\bigr),
\]
uniformly for $N\le n<2N$. This tends to zero, proving \eqref{eq:average-ambient}.

For the actual module $M$, choose generators and nonzero annihilators $\delta_i$, and
use the fixed ambient torsion module $P=\bigoplus_i R_0/R_0\delta_i$. The injection of
Iwasawa algebras and evaluation on generators give
\[
  \dim\Hom_{R_\Gamma}(M,W_n)\le\dim\Hom_{R_0}(P,W_n).
\]
This proves \eqref{eq:average-subgroup}.
\end{proof}

\begin{remark}[Why averaging is essential]\label{rem:averaging}
Torsion over the full Iwasawa algebra does not imply torsion after every scalar
specialization. For example, a module killed by $z-1$ for a fixed scalar group element
$z$ may specialize to a free module in the symplectic directions at the trivial scalar
character. The proof sums over a long interval of distinct scalar characters; it makes
no assertion that every specialization is torsion and no pointwise little-$o$ assertion
in depth.
\end{remark}

\section{The arithmetic reduction over the rational numbers}\label{sec:arithmetic}

We now give the arithmetic deduction from the averaged estimate
\eqref{eq:average-subgroup}. In particular, the deduction in this section has that
estimate as an explicit hypothesis. We use the actual division-field Galois group and
the ambient transfer from Proposition \ref{prop:subgroup}. No semisimplicity theorem for
the Tate-module Galois representation is used.

\subsection{The actual Galois image and its ambient group}\label{sec:galois-image}

Let $C/\Q$ be a smooth, projective, geometrically connected curve of genus $g\ge 2$, and
let $J$ be its Jacobian. For a finiteness assertion the case $C(\Q)=\varnothing$ needs no
argument. Otherwise fix $b\in C(\Q)$. Choose a prime $p\ge 5$ of good reduction for $C$.
Write
\[
  H=V_pJ,\qquad U=\pi_1^{\mathrm{un}}(C_{\overline{\Q}},b),\qquad
  U^1=U,\quad U^{n+1}=[U,U^n],\quad U_N=U/U^{N+1},
\]
and put
\[
  V_n=\Lie(U^n/U^{n+1}),\qquad W_n=V_n^\vee(1),\qquad d_n=\dim_{\Q_p}V_n.
\]
All dimensions in this section are over $\Q_p$, unless another field is indicated. The
canonical principal polarization gives a nondegenerate alternating pairing
$H\otimes H\longrightarrow\Q_p(1)$. The multiplier character of the resulting Galois
representation
\[
  \rho:G_\Q\longrightarrow\GSp(H)
\]
is the cyclotomic character.

The equivariant surface-Lie presentation \ref{eq:surface-lie} identifies
$\bigoplus_n V_n$ with the free Lie algebra on $H$ modulo the ideal generated by the
symplectic relation $\omega\in\bigwedge^2H$; see also~\cite{labute}
and~\cite[pp.~123--125]{kim-albanese}. The line spanned by $\omega$ is stable under
$\GSp(H)$. Consequently each $V_n$ has a canonical algebraic $\GSp(H)$-action, and its
actual Galois action is the restriction of this action. On the ambient group, the
notation $W_n$ means $V_n^\vee\otimes\mu$, where $\mu$ is the multiplier character.
Restriction to $G_\Q$ recovers $V_n^\vee(1)$. In particular, a scalar $uI$ acts on $V_n$
by $u^n$ and on $W_n$ by $u^{2-n}$.

Choose the ambient uniform compact open subgroup $G_0=\cG$ of
Section \ref{sec:ambient-group}, inside $\GSp(H)(\Q_p)$ after a symplectic choice of
lattice and basis. Because $p$ is odd, a sufficiently small such group is the product
of its scalar subgroup and a principal congruence subgroup of $\Sp(H)$: the required
scalar factor is the unique square root of the multiplier near $1$.

The image of $\rho$ is a compact $p$-adic analytic matrix group. The
uniform-open-subgroup theorem for compact $p$-adic analytic groups~\cite{dixon-et-al}
permits choosing a finite extension $F/\Q$ for which
\[
  F_\infty=F(J[p^\infty]),\qquad \Gamma=\Gal(F_\infty/F)=\rho(G_F)
\]
is uniform and is contained in $G_0$. Here one first chooses a uniform open subgroup of
$\rho(G_\Q)\cap G_0$ and then takes the finite extension defined by its inverse image. We
do not assert that $\Gamma$ is open in $G_0$, or that its algebraic monodromy group is
reductive.

Bogomolov's homothety theorem~\cite{bogomolov} says that the Lie algebra of the original
Tate-module image contains the scalar Lie algebra. It follows that the image contains
an open subgroup of the scalar units near $1$. Passing to an open subgroup preserves
this property. Thus $\Gamma$ contains a nontrivial scalar $uI$ with $u\in1+p\Z_p$; this
scalar has infinite order. Only this homothety assertion from Bogomolov is needed below.

Fix a finite set $T$ of rational places containing $p$, $\infty$, the primes of bad
reduction of $C$, and the primes ramifying in $F$. Write $T_F$ for the places of $F$
above $T$, and $T_{F,f}$ for its finite places. Let $G_{F,T}$ denote the Galois group of
the maximal extension of $F$ unramified outside $T_F$. The division tower is contained in
this extension. These choices will remain fixed throughout the estimates in $n$.

\subsection{The unramified module and induction}

Let $\mathcal H/F_\infty$ be the maximal everywhere-unramified abelian pro-$p$ extension
and put
\[
  \mathcal M=\Gal(\mathcal H/F_\infty),\qquad M=\mathcal M\otimes_{\Z_p}\Q_p,\qquad
  R=\Z_p[[\Gamma]][1/p],\quad A=\Z_p[[G_0]][1/p].
\]
Conjugation gives $\mathcal M$ its natural left Iwasawa-module structure. The algebras
$R$ and $A$ are bounded rational Iwasawa algebras. In particular, neither notation
denotes a ring of power series with arbitrary unbounded denominators.

\begin{proposition}\label{prop:unramified-torsion}
The module $M$ is finitely generated and torsion over $R$.
\end{proposition}

\begin{proof}
The Weil pairing implies that $F_\infty$ contains the cyclotomic $\Z_p$-extension of $F$.
The finite-generation assertion immediately preceding Corollary 4.8 in
\cite[author's preprint, p.~29]{venjakob}, and Corollary 4.8(ii) there, apply to the
everywhere-unramified module $\mathcal M$. They give finite generation and torsion over
$\Z_p[[\Gamma]]$. Inverting $p$ gives the assertion. The cited corollary applies to a
uniform $p$-adic Lie extension containing the cyclotomic extension; it does not require
pseudo-nullity or finite generation over a subgroup of codimension one.
\end{proof}

\begin{lemma}\label{lem:arithmetic-induction}
The natural homomorphism $R\longrightarrow A$ is injective, and the algebraically induced
module
\[
  \widetilde M=A\otimes_R M
\]
is finitely generated and torsion over $A$. For every finite-dimensional algebraic
representation $W$ of $\GSp(H)$ there is a natural identification
\begin{equation}\label{eq:adjunction}
  \Hom_A(\widetilde M,W)\simeq\Hom_R(M,W|_\Gamma).
\end{equation}
\end{lemma}

\begin{proof}
For each open normal subgroup $N\subset G_0$, the inclusion $\Gamma/(\Gamma\cap N)\subset
G_0/N$ gives an injective map of integral group algebras. The subgroups $\Gamma\cap N$ are
cofinal among the open neighborhoods of the identity in $\Gamma$. Taking inverse limits
proves injectivity of the integral Iwasawa-algebra map; inverting $p$ proves injectivity
of $R\to A$.

The Iwasawa algebras of the uniform groups in question are noetherian domains, and hence
Ore domains; see~\cite[Section 2.1]{venjakob}. Choose finitely many $R$-generators
$m_1,\ldots,m_q$ of $M$. Since $M$ is torsion, for each $i$ there is a nonzero $f_i\in R$
such that $f_i m_i=0$. The image of $f_i$ in $A$ is nonzero and annihilates $1\otimes m_i$.
In the skew field of fractions $Q(A)$, this image is invertible, so
\[
  1\otimes(1\otimes m_i)=f_i^{-1}\otimes f_i(1\otimes m_i)=0
  \qquad\text{in }Q(A)\otimes_A\widetilde M.
\]
These elements generate $\widetilde M$, proving that it has rank zero over $A$. Finite
generation is immediate from the same generators. This argument requires neither
flatness of $A$ over $R$ nor a common two-sided annihilator of $M$.

Equation \eqref{eq:adjunction} is ordinary extension-of-scalars adjunction. The algebraic
Hom spaces here agree with the continuous Hom spaces used in Galois cohomology. Indeed,
pull a module homomorphism back along a compact finite-generator presentation of
$\mathcal M$. On the free module it has the form $(a_i)\mapsto\sum_i a_iw_i$ for fixed
vectors $w_i$. An algebraic representation admits a stable lattice for the compact group,
so its completed group-algebra action is continuous. The map on the free module, and
therefore the descended map, is continuous. Inverting $p$ does not change the Hom space
with this finite-dimensional target.
\end{proof}

\subsection{Strict localization kernels and global second cohomology}

For a finite-dimensional representation $W$ of $G_{F,T}$, define
\[
  \Sha^1_T(F,W)=\ker\left(H^1(G_{F,T},W)\longrightarrow
  \bigoplus_{v\in T_{F,f}}H^1(G_{F_v},W)\right).
\]
For $p$ odd, the positive-degree cohomology of the archimedean decomposition groups with
rational $p$-adic coefficients is zero; omitting those places does not affect this kernel.

\begin{lemma}\label{lem:strict-localization}
For $n\ge 3$, there is an injection
\begin{equation}\label{eq:strict-localization}
  \Sha^1_T(F,W_n)\hookrightarrow\Hom_R(M,W_n).
\end{equation}
\end{lemma}

\begin{proof}
Take the infinite-order scalar $uI\in\Gamma$ chosen above. If $f:\Gamma\to W_n$ is a
continuous $1$-cocycle, centrality gives
\[
  f(u\gamma)=f(u)+u^{2-n}f(\gamma)=f(\gamma)+\gamma f(u)=f(\gamma u).
\]
Consequently
\[
  (u^{2-n}-1)f(\gamma)=(\gamma-1)f(u).
\]
For $n\ge 3$ the scalar on the left is nonzero, so $f$ is the coboundary of
$(u^{2-n}-1)^{-1}f(u)$. Thus $H^1(\Gamma,W_n)=0$.

Let $N=\Gal(F_T/F_\infty)$. The action of $N$ on $W_n$ is trivial, because the action on
the graded surface Lie algebra factors through the action on $H$, and the cyclotomic
character is also trivial on $N$. Inflation--restriction now gives an injection
\[
  H^1(G_{F,T},W_n)\hookrightarrow H^1(N,W_n)^\Gamma=\Hom_{\mathrm{cont}}(N,W_n)^\Gamma.
\]
A continuous homomorphism from the compact group $N$ to the additive group of $W_n$ has
compact pro-$p$ image, and therefore factors through the maximal abelian pro-$p$ quotient
of $N$.

If the original cohomology class is locally trivial at a place $v\in T_{F,f}$, its
restriction to $G_{F_v}$ is a coboundary. On the intersection of $N$ with that
decomposition group, this coboundary vanishes since $N$ acts trivially on $W_n$. The
resulting homomorphism on $N$ thus vanishes on every decomposition group over the places
in $T_{F,f}$. Outside $T_F$ the extension already is unramified. It follows that the
homomorphism factors through $\mathcal M$, in fact through the quotient of
$\mathcal M$ in which the places above $T_{F,f}$ split completely. Equivariance and
rationalization give \eqref{eq:strict-localization}. This is the strict-localization
argument used in~\cite[preprint, pp.~12--13]{coates-kim}; the scalar calculation above
supplies its inflation--restriction hypothesis in the present setting.
\end{proof}

\begin{proposition}\label{prop:second-cohomology}
For $n\ge 3$, put $h_n=\dim H^2(G_{\Q,T},V_n)$. Then
\begin{equation}\label{eq:second-cohomology}
  h_n\le\dim\Hom_A(\widetilde M,W_n)+\sum_{v\in T_{F,f}}\dim H^0(G_{F_v},W_n).
\end{equation}
\end{proposition}

\begin{proof}
Poitou--Tate duality identifies the dimension of the kernel of localization on
$H^2(G_{F,T},V_n)$ with $\dim\Sha^1_T(F,W_n)$. Local Tate duality identifies the dimension
of $H^2(G_{F_v},V_n)$ with that of $H^0(G_{F_v},W_n)$. These standard duality statements
give
\[
  \dim H^2(G_{F,T},V_n)\le\dim\Sha^1_T(F,W_n)
  +\sum_{v\in T_{F,f}}\dim H^0(G_{F_v},W_n).
\]
The same use of global and local duality is detailed in
\cite[preprint, pp.~12--13]{coates-kim}. Apply Lemma \ref{lem:strict-localization} and
\eqref{eq:adjunction}. Finally, restriction from $\Q$ to $F$ is injective on rational
$p$-adic cohomology: its composition with corestriction is multiplication by the
nonzero integer $[F:\Q]$. This proves \eqref{eq:second-cohomology}. Notice that this step
changes only an upper bound on $H^2$; it does not change the base field in the global
Euler characteristic used below.
\end{proof}

\subsection{The local terms, including bad reduction}

\begin{lemma}\label{lem:local}
For the fixed $F$ and $T$, there is a constant $B$ such that, for $n\ge 3$,
\begin{equation}\label{eq:local-invariants}
  \sum_{v\in T_{F,f}}\dim H^0(G_{F_v},W_n)\le Bn^2 g^n.
\end{equation}
No semisimplicity assertion for the Tate-module representation or for a Frobenius
operator is required.
\end{lemma}

\begin{proof}
The iterated bracket map is a Galois-equivariant surjection $H^{\otimes n}\twoheadrightarrow V_n$.
Dualizing and twisting gives
\begin{equation}\label{eq:tensor-injection}
  W_n\hookrightarrow H^1_{\mathrm{et}}(C_{\overline{\Q}},\Q_p)^{\otimes n}(1).
\end{equation}
It suffices to bound the invariants of the representation on the right.

First take $v\nmid p$. Pass to a fixed finite extension of $F_v$ over which $J$ has
semistable reduction; taking invariants over this extension can only increase their
dimension. If $t$ is the toric rank of the semistable reduction, Raynaud's description
gives a Frobenius-stable filtration of $H^1_{\mathrm{et}}(C_{\overline{F_v}},\Q_p)$ whose
graded parts have weights $0,1,2$ and dimensions
\[
  t,\qquad 2g-2t,\qquad t,
\]
respectively, where $0\le t\le g$. This is the degree-one weight description used in the
local calculation of~\cite[Lemma 6, pp.~124--125]{kim-albanese}. We use geometric
Frobenius, so that its eigenvalues on a weight-$w$ part have complex absolute value
$q^{w/2}$ and the twist $(1)$ multiplies them by $q^{-1}$.

An eigenvalue equal to $1$ in the tensor representation in \eqref{eq:tensor-injection}
can consequently occur only in tensor terms of total weight $2$ before twisting. These
terms have either one weight-$2$ factor and all other factors of weight $0$, or two
weight-$1$ factors and all other factors of weight $0$. Their total dimension is
\[
  nt^n+\binom{n}{2}(2g-2t)^2t^{n-2}=O_g(n^2g^n).
\]
For $t=0$ and $n\ge 3$, both terms are zero. The dimension of an invariant space is
bounded by the algebraic multiplicity of the Frobenius eigenvalue $1$. This argument
therefore does not assume that Frobenius is semisimple.

For $v\mid p$, let $H^1_p$ denote the degree-one \'etale cohomology in
\eqref{eq:tensor-injection}. Its Hodge--Tate decomposition has the form
\[
  H^1_p\otimes_{\Q_p}\C_p\simeq\C_p^{\oplus g}\oplus\C_p(-1)^{\oplus g}.
\]
After taking the $n$th tensor power and twisting by $(1)$, the multiplicity of
$\C_p(0)$ is $ng^n$: exactly one factor must come from $\C_p(-1)^{\oplus g}$. There is
an injection
\[
  H^0(G_{F_v},(H^1_p)^{\otimes n}(1))\otimes_{\Q_p}F_v\hookrightarrow
  \bigl((H^1_p)^{\otimes n}(1)\otimes_{\Q_p}\C_p\bigr)^{G_{F_v}}.
\]
The space on the right has dimension $ng^n$ over $F_v$, since
$\C_p(r)^{G_{F_v}}=0$ for nonzero $r$. This gives the required $ng^n$ bound over
$\Q_p$. Summing over the fixed finite set $T_{F,f}$ proves \eqref{eq:local-invariants}.
\end{proof}

\begin{corollary}\label{cor:arithmetic-average}
Assume the averaged estimate \eqref{eq:average-subgroup} for the arithmetic module $M$.
Equivalently, by \eqref{eq:adjunction}, its conclusion holds for the ambient module
$\widetilde M$. Then
\begin{equation}\label{eq:arithmetic-average}
  \frac1N\sum_{N\le n<2N}\frac{h_n}{d_n}\longrightarrow 0.
\end{equation}
Moreover, the sequence $h_n/d_n$ is bounded.
\end{corollary}

\begin{proof}
By Proposition \ref{prop:second-cohomology}, Lemma \ref{lem:local}, and the dimension
asymptotic \ref{eq:dimension-asymptotic}, with $\lambda=g+\sqrt{g^2-1}>g$, we have
\[
  \frac{h_n}{d_n}\le\frac{\dim\Hom_A(\widetilde M,W_n)}{d_n}
    +O_{F,T,C}\bigl(n^3(g/\lambda)^n\bigr).
\]
The first term has dyadic average tending to zero by \eqref{eq:average-subgroup} and
\eqref{eq:adjunction}; the second tends to zero exponentially.

For boundedness, choose $q$ generators of $\widetilde M$ over $A$. Evaluation on those
generators injects $\Hom_A(\widetilde M,W_n)$ into $W_n^{\oplus q}$, so its dimension is
at most $qd_n$. Each local invariant space has dimension at most $d_n$. Equation
\eqref{eq:second-cohomology} therefore bounds $h_n/d_n$ uniformly for $n\ge 3$; the
finitely many initial terms can be included by enlarging the constant.
\end{proof}

\subsection{From a degree average to the cumulative dimensions}

\begin{lemma}\label{lem:cumulative}
Let $d_n>0$ satisfy $d_n\sim\lambda^n/n$ for some $\lambda>1$, and let $0\le b_n\le B$.
If
\[
  \frac1N\sum_{N\le n<2N} b_n\longrightarrow 0,
\]
then, writing $D_N=\sum_{n\le N}d_n$,
\[
  \liminf_{N\to\infty}\frac{\sum_{n\le N}d_n b_n}{D_N}=0.
\]
In fact the dyadic averages of this last quotient tend to zero.
\end{lemma}

\begin{proof}
The dimension asymptotic implies
\[
  D_N\sim\frac{\lambda}{\lambda-1}\frac{\lambda^N}{N}.
\]
For example, this follows by splitting the sum into its last fixed number of terms
and an exponentially small earlier part, and then letting the number of retained
terms increase. In particular, for every fixed integer $R\ge 1$,
$D_{N-R}/D_N\longrightarrow\lambda^{-R}$.

Put $r_N=D_N^{-1}\sum_{n\le N}d_n b_n$. The first $N-R$ terms contribute at most
$BD_{N-R}/D_N$, while each of the last $R$ coefficients $d_{N-r}/D_N$ is at most $1$.
Hence
\[
  r_N\le B\frac{D_{N-R}}{D_N}+\sum_{r=0}^{R-1}b_{N-r}.
\]
Average this inequality over $M\le N<2M$, with $R$ fixed. Each shifted average of
$b_{N-r}$ tends to zero: its difference from the corresponding unshifted dyadic
average is bounded by $2rB/M$. Therefore
\[
  \limsup_{M\to\infty}\frac1M\sum_{M\le N<2M}r_N\le B\lambda^{-R}.
\]
Letting $R$ tend to infinity proves the assertion, since $r_N\ge 0$.
\end{proof}

Applying this lemma with $b_n=h_n/d_n$, Corollary \ref{cor:arithmetic-average} gives a
sequence $N_j\to\infty$ such that
\begin{equation}\label{eq:cumulative-h2}
  \sum_{n\le N_j}h_n=o(D_{N_j}).
\end{equation}
This conclusion is a subsequence statement. Pointwise decay of $h_n/d_n$ has not been
asserted or used.

\subsection{Complex conjugation and the final dimension comparison}

\begin{lemma}\label{lem:conjugation}
Let $c$ be complex conjugation, and let $V_n^-$ be its $(-1)$-eigenspace. Then
\begin{equation}\label{eq:conjugation}
  \dim V_n^-=(1/2+o(1))d_n
\end{equation}
as $n\to\infty$, in all degrees.
\end{lemma}

\begin{proof}
Comparison with complex cohomology gives $\tr(c\mid H)=0$: complex conjugation exchanges
the two Hodge summands of dimension $g$. It acts by $-1$ on $\omega\simeq\Q_p(1)$. Let
$\mathfrak l=\bigoplus_n V_n$. The equivariant quadratic resolution of its enveloping
algebra, as in the surface-Lie presentation, therefore gives
\[
  \sum_{n\ge 0}\tr(c\mid U(\mathfrak l)_n)t^n=\frac1{1-t^2}.
\]
Define $b_m(x)$ for an operator $x$ preserving the presentation by
\[
  \log\left(\sum_{n\ge 0}\tr(x\mid U(\mathfrak l)_n)t^n\right)
  =\sum_{m\ge 1}\frac{b_m(x)}m t^m.
\]
The preceding identity gives $b_m(c)=1+(-1)^m$, while evaluation at the identity gives
$b_m(1)=\lambda^m+\lambda^{-m}$. Equivariant PBW and M\"obius inversion yield
\[
  n\tr(c\mid V_n)=\sum_{r\mid n}\mu(r)b_{n/r}(c^r).
\]
For odd $r$, the summand is bounded in absolute value by $2$. For even $r$, we have
$r\ge 2$ and the summand is bounded by $2\lambda^{n/2}$. Consequently
\[
  \tr(c\mid V_n)=O_g\left(\frac{\tau(n)\lambda^{n/2}}{n}\right)=o(d_n).
\]
Since $c$ is an involution in characteristic zero, $\dim V_n^-=(d_n-\tr(c\mid V_n))/2$,
proving \eqref{eq:conjugation}. For odd $n$ the displayed inversion in fact gives trace
zero exactly.
\end{proof}

\begin{proposition}\label{prop:dimension-comparison}
Under the averaged estimate \eqref{eq:average-subgroup}, there are arbitrarily large
depths $N$ for which
\begin{equation}\label{eq:dimension-comparison}
  \dim H_f^1(G_{\Q,T},U_N)<\dim U_N^{\mathrm{dR}}/F^0.
\end{equation}
Here the source imposes the usual crystalline condition at $p$ and unramifiedness
outside $T$.
\end{proposition}

\begin{proof}
At a good prime away from $p$, the eigenvalues on $V_n$ have weight $-n$, because $V_n$
is a quotient of $H^{\otimes n}$. In particular, $H^0(G_{\Q,T},V_n)=0$. The global Euler
characteristic over $\Q$ is therefore
\begin{equation}\label{eq:euler-characteristic}
  \dim H^1(G_{\Q,T},V_n)=\dim V_n^-+h_n.
\end{equation}
This is the Euler-characteristic formula used in~\cite[pp.~123--124]{kim-albanese}
and~\cite[preprint, p.~12]{coates-kim}.

Successive central extensions of $U_N$ have kernels $V_n$. The fibers of the
corresponding maps in nonabelian cohomology have dimension at most
$\dim H^1(G_{\Q,T},V_n)$. Induction on $N$, and the fact that additional local Selmer
conditions only decrease the dimension, give
\[
  \dim H_f^1(G_{\Q,T},U_N)\le\sum_{n\le N}\dim H^1(G_{\Q,T},V_n).
\]
Combining \eqref{eq:euler-characteristic}, Lemma \ref{lem:conjugation}, and
\eqref{eq:cumulative-h2}, we obtain along the selected subsequence
\begin{equation}\label{eq:selmer-dimension}
  \dim H_f^1(G_{\Q,T},U_{N_j})\le(1/2+o(1))D_{N_j}.
\end{equation}

On the de Rham side, the degree-one homology has Hodge types $(-1,0)$ and $(0,-1)$, each
with multiplicity $g$. Thus $\dim F^0(H^{\mathrm{dR}})^{\otimes n}=g^n$. The
iterated-bracket surjection onto $V_n^{\mathrm{dR}}$ is strict for the Hodge filtration,
as a morphism of the corresponding mixed Hodge structures; the resulting dimension
statement descends to the algebraic de Rham realization. Consequently
\[
  \dim F^0 V_n^{\mathrm{dR}}\le g^n.
\]
This is also the explicit Hodge estimate in~\cite[pp.~123--124]{kim-albanese}.
Strictness on the successive lower-central quotients gives
\begin{equation}\label{eq:derham-dimension}
  \dim U_N^{\mathrm{dR}}/F^0\ge\sum_{n\le N}(d_n-g^n)=(1-o(1))D_N,
\end{equation}
since $g<\lambda$. Equations \eqref{eq:selmer-dimension} and \eqref{eq:derham-dimension}
prove \eqref{eq:dimension-comparison} for all sufficiently large members of the
subsequence.
\end{proof}

\begin{corollary}\label{cor:finiteness}
Assume the averaged estimate \eqref{eq:average-subgroup}. Then the Chabauty--Kim set of
$C/\Q$ is finite at some finite depth, and hence at every sufficiently large depth. In
particular, $C(\Q)$ is finite.
\end{corollary}

\begin{proof}
Choose a depth satisfying Proposition \ref{prop:dimension-comparison}. The localization
image of the global Selmer variety lies in a proper Zariski-closed subset of the affine
de Rham quotient $U_N^{\mathrm{dR}}/F^0$. There is consequently a nonzero regular
function on that quotient vanishing on the localization image. Kim's unipotent
Albanese density theorem says that its pullback to any residue disk of $C(\Q_p)$ is not
identically zero; the pullback is a Coleman function. These statements, and the resulting
dimension criterion, are~\cite[Theorem 1 and Section 3, pp.~120--121]{kim-albanese}.

On the compact $\Q_p$-points of a residue disk, a nonzero such analytic function has
finitely many zeros. There are finitely many residue disks, so the inverse image of the
localization image is finite. It contains $C(\Q)$. The Chabauty--Kim sets are nested as
the depth increases; thus finiteness at this one depth implies finiteness at every
greater depth.
\end{proof}

\begin{remark}\label{rem:auxiliary-field}
All uses of the auxiliary field $F$ occur in upper bounds on the second cohomology.
The Euler characteristic \eqref{eq:euler-characteristic} and the final local dimension
comparison are over $\Q$. In particular, no factor $[F:\Q]$ has been introduced into
the final one-half gap. The proof does not automatically extend the same conclusion to
a curve over an arbitrary number field: after restriction of scalars the local
geometric space has higher dimension, and an ambient dimension deficit alone does not
give the one-variable analytic finiteness argument used above.
\end{remark}

\begin{remark}\label{rem:dependencies}
The corollary is a deduction from \eqref{eq:average-subgroup}, not an independent proof of
that estimate. The arithmetic steps require Bogomolov's homotheties, the unramified
Iwasawa torsion theorem, standard local and global duality and weight comparisons, and
Kim's dimension criterion. They require neither semisimplicity of the actual Tate-module
representation nor a finiteness theorem for families of pointed curves.
\end{remark}

\section{Scope, dependencies and review obligations}

\subsection{What semisimplicity has been replaced by}

The ambient representation-theoretic decomposition uses complete reducibility for the
algebraic group $\Sp_{2g}$ in characteristic zero. It does not use complete reducibility
of its restriction to the actual Galois image. The surface-Lie construction extends to
the full ambient group, so this restriction is precisely the original representation,
with its original extension data.

The unramified Iwasawa module remains attached to the actual division-field tower. The
ambient torsion module is an auxiliary algebraic object formed from its annihilators;
no field extension with full symplectic Galois image is postulated. Only closedness of
the actual compact image, and the resulting injection of completed group algebras, are
needed. Bogomolov's homothety assertion remains necessary in the stated argument for the
vanishing of the inflation term. His algebraicity assertion and the Xie--Yang
semisimplicity theorem are not used.

One must not instead take coinvariants of the same arithmetic module under a putative
unipotent radical and assume torsion persists. For instance, with
$\Gamma=\Z_p\times\Gamma'$ and $u$ a generator of the first factor, the torsion module
\[
  R_\Gamma/R_\Gamma(u-1)
\]
has coinvariants isomorphic to $R_{\Gamma'}$, which has rank one. The ambient
construction avoids this problem by preserving the original nonzero annihilators.

\subsection{Why the argument currently stops at \texorpdfstring{$\Q$}{Q}}

For a curve over a general number field $K$, the relevant local space obtained from
restriction of scalars has dimension $[K:\Q]$. A nonzero analytic equation on this
space need not have a finite zero set. Dogra's method~\cite{dogra} controls intersections
on subvarieties of the restriction of scalars, together with kernels of localization.
These relative estimates are not supplied merely by a normalized bound on the total
$H^2$ obstruction.

Schematically, a required comparison has the form
\[
  \sum_{i\le N}c_i(Z)-\sum_{i<N}\kappa_i>\dim Z,
\]
where $c_i(Z)$ is a graded intersection codimension for a relevant subvariety $Z$, and
$\kappa_i$ measures a localization kernel, with appropriate Selmer conditions. An estimate
$o(D_N)$ for a total error does not control it relative to a possibly much smaller
codimension. No assertion that the present averaging proves this comparison is made.
Finiteness of $C(K)$ for general $K$ is therefore outside the conclusion of this draft.

\subsection{The points on which the candidate should be tested}

The proposed estimates are written as complete arguments so that they can be checked or
refuted precisely. The central obligations are:
\begin{enumerate}
  \item The injection of bounded Iwasawa measures into the stated $p$-adically completed
  enveloping algebra, with action compatible with all algebraic representations in the
  weight window.
  \item Integral PBW spanning for the \emph{actual image order}, and the reduction of its
  cokernel. Replacing this order by a saturated matrix lattice, or by its image on
  reduced representation lattices, would invalidate the proof.
  \item Uniformity of the character estimates in the highest weight, together with the
  dimension-weighted tail bound needed for $K=\sqrt N\log N$.
  \item The reduction to one fixed everywhere-unramified torsion module and the
  finite-place local estimates. The much larger module allowing arbitrary ramification
  at $T$ must not be substituted for the unramified module.
  \item The passage from graded averages to cumulative Selmer dimensions. Smallness at
  isolated individual degrees is insufficient, which is why the shifted-window argument
  is included.
\end{enumerate}
The manuscript provides no effective value of the first successful depth and no
explicit algorithm for computing the finite set of rational points. It also makes no
claim of priority for the aggregate estimate or for the combination of these ideas.
The dependency simplification is a formal result within the proposed framework; it is
not a substitute for independent verification of the framework's new estimates.

\phantomsection

\end{document}